\documentclass[11pt]{article}
\pdfmapfile{+lm.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+cm.map}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,hyperref}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\title{The second homotopy type and persistence of open Vietoris--Rips complexes of flat tori}
\author{Requirebuzz}\date{}
\begin{document}\maketitle
\begin{abstract}
A lattice presentation computes the second homotopy and integral second homology of the open Vietoris--Rips filtration of a flat torus, determines its Postnikov two-type at each scale, and realizes every finite sequence of surjections of finitely generated abelian groups in a simply connected scale window. The maximal death-to-birth ratio of a positive-birth degree-two bar on an $n$-dimensional flat torus is $\lambda_k\sqrt n+O_k(n^{1/3})$. The leading constant equals $1/2$ in characteristics zero and two and $\sqrt2/(1+\sqrt3)$ in characteristic three. We give a finite variational formula in positive characteristic and show that characteristic three exceeds every other characteristic by a uniform positive gap. We also compute the two-type of every flat two-torus.
\end{abstract}

\section{The lattice presentation}
Let $T=E/L$, with $E$ Euclidean and $L$ a full lattice, and $X_r=\mathrm{VR}_{<r}(T)$. Put $S_r=\{v\in L:\norm v<3r\}$, $D_r=\langle S_r\rangle$, and $G_r=L/D_r$. Let $P_r$ have additive generators $[v]$, $v\in S_r$, with $[0]=0$ and relations $\sum_{i=0}^3[v_i]=0$ whenever antisymmetric edge vectors $f_{ij}$ satisfy
\[
v_i=\sum_{j\ne i}f_{ij},\qquad \norm{f_{ij}}<r.
\]
Set $N_r=\ker(P_r\to L)$, where $[v]\mapsto v$.
\begin{theorem}
Naturally in scale, $\pi_1(X_r)=G_r$, $\pi_2(X_r)\cong N_r$, and $H_2(X_r;\Z)\cong\bigwedge^2G_r\oplus N_r$. The $\pi_1$ action on $\pi_2$ is trivial. At each scale the two-type is $K(G_r,1)\times K(N_r,2)$.
\end{theorem}
\begin{proof}
Replace each simplex by its ordered tuples with repetitions. Inserting a fixed vertex contracts the tuple complex over each simplex, so the projection and the section from a total order are homotopy inverses by the contractible-carrier argument. Decorate every occurrence pair with an independent lift $a_{ij}$ of $x_j-x_i$ of norm below $r$. The forgetful projection has the section selecting a fixed shortest lift on each ordered pair (zero on a repeated point). A prism from the decorated tuple to its section keeps the original lifts on bottom-bottom edges and uses the fixed lifts on all other edges. The prescription restricts to faces, so forgetting preserves homotopy type.

The zero-winding subcomplex $Y$ (the winding is $a_{01}+a_{12}-a_{02}$) is the quotient of the ordered Rips complex on $E$ by simultaneous lattice translation. Upstairs each finite subcomplex contracts by linear interpolation, subdividing time so the prisms remain short. Weak contractibility implies contractibility, and the equivariant barycentre map to $E$ establishes a free properly discontinuous action. Thus $Y$ is $K(L,1)$. Every short winding $v$ occurs using the three edges $v/3$, yielding the stated fundamental group.

Relative chains vanish below degree two. All triangles with a given winding give the same relative class: the space of lifted initial points and short successive displacements with this sum is convex. Subdivide a path there and change one vertex at a time; the tetrahedron recording its old and new occurrences has two zero-winding faces, and equates the two remaining faces in the relative complex. In a tetrahedron the signed face windings are divergences on its dual $K_4$, since each edge is shared by two faces with opposite signs. Conversely restore these signs to recover the six decorated edges; the sums on each face are zero modulo $L$, so the vertices exist modulo $L$. Thus $H_2(X_r,Y)=P_r$ and the boundary map sends $[v]$ to $v$. This also gives $[-v]=-[v]$: route $v/3$ on each of the three edge-disjoint paths between its source and sink.

For $v\in S_r,w\in L$ translate a winding-$v$ triangle around $w$ in $m$ steps. Use vertical lifts $w/m$ and the horizontal lifts plus $w/m$ on diagonals. For large $m$ they are short, and the side triangles have zero winding. Their class is $v\wedge w$ and bounds the prism with end caps cancelled. Therefore $H_2(Y)\to H_2(X_r)$ factors through $\bigwedge^2G_r$, which the classifying map to $K(G_r,1)$ detects injectively by cross products of cyclic factors. The remaining quotient is $N_r$.

The universal cover is the decorated construction on $E/D_r$: one vertex lift forces all others, all faces close modulo $D_r$, and flags in the barycentric subdivision lift uniquely from a lifted occurrence. The preceding calculation does not need cocompactness, and upstairs the short vectors are the same and generate $D_r$. Its integral $H_2$ is $N_r$. Hurewicz and projection give the splitting, natural by the quotient maps upstairs as scale increases. Deck transformations preserve windings. Finally a classifying map and an $N_r$-valued two-cocycle inducing the projection on homology (by the universal coefficient theorem) give the product two-type. No coherent choice of the product equivalences across scales is asserted.
\end{proof}

\section{Realization of finite surjection sequences}
Write $d=(1+\sqrt3)^{-1}$. For a flow with three or four nonzero demands use $Q=\sum_i\norm{v_i}^2<r\sum_{i<j}\norm{v_i-v_j}$. With four demands, the sum of squared differences is $4Q$, giving $r>\lambda/\sqrt6$ for shortest lattice length $\lambda$. With three demands, the squared differences of those three sum to $3Q$ and their squared distances to zero sum to $Q$, giving $r>d\lambda$. Three unit vectors about the origin at angles $120^\circ$ attain the threshold by taking the six flows of norm $d$ parallel to the demand differences.

For three demands and a fourth zero, the minimum maximal edge norm $\mu$ equals the maximum of $\sum_i\langle v_i,z_i\rangle$ over $z_4=0$ and $\sum_{i<j}\norm{z_i-z_j}\le1$, by duality of the quotient norm. At the regular triangle the maximizing $z_i=d v_i/3$ is unique: comparison against the threshold flow forces each difference to be in the prescribed direction and noncollinearity forces a common multiplier. Compactness and the difference-quotient bounds at old and new maximizers therefore show that edge lengths $1+\epsilon w_i$ give
\[
\mu=d+\epsilon d(w_1+w_2+w_3)/3+o(\epsilon),
\]
uniformly on compact weight sets. Perturb a regular simplex with prescribed lengths $1+\epsilon w_{ij}$ (the Gram matrix stays positive). Its vertex differences generate a lattice; before perturbation a zero-sum integer coefficient vector has squared norm $\sum x_i^2/2$, so only roots have length near one, uniformly by quadratic comparison. Near scale $d$, all roots and only roots are short, and four-demand relations are absent. Three roots summing to zero are a triangle. Consequently $N_r$ is naturally the first homology of the complete graph filled with precisely the triangles whose threshold lies below $r$.

Here is the required encoding of a graph $G$ on vertices $U$ with spanning tree $B$. Use weight $-1$ on graph edges and $3$ on nonedges. Add a vertex $z_e$ for each nonedge and each edge of $B$, and an apex $o$. Use weights $10$ on $oi$ for $i\in U$, $-30$ on $oz_e$, $-3$ on $z_ei$ when $i\in e$ and $10$ otherwise, and $10$ between auxiliary vertices. Near weight-sum threshold zero contract the star of $o$. Triangles through $o$ with auxiliary vertices kill all auxiliary edge generators. A triangle with one auxiliary vertex and two original vertices kills exactly its prescribed nonedge or tree edge. Triangles with more auxiliary vertices impose nothing further, and on $U$ the remaining triangles are precisely graph triangles.

A finite surjection sequence is a common finite free abelian group modulo an increasing sequence of finitely generated kernels. In a subdivided bouquet encode their generators as edge words. For each word attach a triangulated cylinder with independent upper-circle vertices and cap its upper circle with a cone. The cap with one chosen triangle removed collapses to the upper circle; the cylinder retracts to the bouquet. Thus that single face switches on the relation without additional homology. Bisect all edges and cone each resulting hexagonal triangle boundary from its own centre. Now the only graph triangles are these small faces, because the subdivided old graph is triangle-free and centre vertices are independent. Switch on each chosen small face by giving its two centre edges weight $q\in(.4,.6)$, leaving its third edge at $-1$. Its weight sum $2q-1$ varies near zero, adjacent faces have sum at most $q-2$, and all nongraph triangles on $U$ still have sum at least one. Auxiliary elimination is unchanged. The expansion of the actual threshold and continuity let $q$ attain each prescribed transition time independently within a common positively affinely rescaled window. At the transition itself the open convention retains the older group. This realizes the full finite sequence, with maps, in $\pi_2$ and integral $H_2$. Conversely, over a window with a fixed set of short roots only relations are added, so maps are surjections.

\section{Integer and characteristic-zero persistence}
Put $B_r(k)=\ker(P_r\otimes k\to L\otimes k)$ for a field $k$ and $B_r(\Z)=N_r$. The relative argument gives $B_r(k)=H_2(X_r;k)$ modulo the image of all sufficiently small scales. There are finitely many changes below diameter (finitely many bounded lattice vectors and demand tuples), and above diameter $X_r$ is a simplex. Hence the maximal ratio for positive-birth bars is the supremum $M_n^k$ of $s/r$ with a nonzero map $B_r(k)\to B_s(k)$, over $n$-dimensional flat tori.

\begin{lemma}\label{walk}
A finite zero-sum list of Euclidean unit-ball vectors in dimension $n$ admits a walk from the empty to the full subset by inserting or deleting one index at a time, with maximal norm $\sqrt n/2+O(n^{1/3})$. The leading coefficient is optimal.
\end{lemma}
\begin{proof}
Let $Ae_i=v_i$, $h=n+1$. Connect the zero and one vertices by an edge path in $[0,1]^m\cap\ker A$. At any point $x$ of the path at most $h$ coordinates are fractional, since otherwise there are at least two independent face directions. Independently Bernoulli round to $z$ with mean $x$. Set $e=A(z-x)$, $D=\operatorname{diag}(x_i(1-x_i))$, $C=ADA^t$, $b=h^{2/3}$, $S=(C+bI)^{-1}$. With probability at least $.98$,
\[
\norm e\le K\sqrt h,\qquad \norm{bSe}^2\le h/4+Kh^{5/6}
\]
for an absolute $K$. Indeed the covariance of $bSe$ has trace at most $h/4$ and operator norm at most $b$. For an independent centred sum of summands of norm at most one, the variance of its squared norm is at most $\operatorname{tr}N+2\operatorname{tr}N^2$, expanding diagonal squares and pairwise inner products with covariance $N$. Markov and Chebyshev give the stated bounds.

Fix a successful sample, put $\eta=Kh^{-1/6}$, $\delta=DA^tSe$ and $y=x+(1-\eta)(z-x-\delta)$. Since $|\delta_i|\le\eta x_i(1-x_i)$, $y$ lies in the cube and $\norm{y-z}_1\le2\eta h$, while $A(y-x)=(1-\eta)bSe$. In an independent rounding of $y$ to $u$, the number $J$ of changes from $z$ has $\mathbb E2^J\le e^{2\eta h}$, and $\mathbb E\norm{A(u-x)}^2\le\norm{A(y-x)}^2+2\eta h$. Conditional expectation on $J\le6\eta h$ thus supplies a nearby candidate with squared norm at most $R_0^2=h/4+O(h^{5/6})$.

Candidates differing by $l$ unit steps can be joined at squared radius $R_0^2+l$: at vector $p$ choose the remaining step with inner product against $p$ no higher than the average; with $j$ steps to target $q$, the next squared norm is at most $(1-1/j)\norm p^2+\norm q^2/j+1$. In the graph enlarged to squared radius $R_0^2+(12K+2)h^{5/6}$, successful samples with candidates in distinct components have Hamming distance greater than $h^{5/6}$. One component has probability $>.9$; otherwise split successes into two unions of components each of probability at least $.03$. Hamming distance to one union has variance at most $h$ by bounded martingale differences for independent coordinate exposure, and at least $.03^2 h^{5/3}$ by the independent-copy variance identity. This is impossible for large $h$. This dominant component is locally constant along the path by total-variation continuity, since nearby parameters share a successful sample and its candidates connect. At the endpoints it contains the two deterministic samples. Bounded $h$ can be treated by successively changing the at most $h$ coordinates on each edge. A regular simplex of $n+1$ unit vectors proves optimality, because a subset of size $j$ has squared sum $j(n+1-j)/n$.
\end{proof}

For short vectors at $r$, apply the lemma at norm bound $3r$ to any zero-sum list with repetitions and signs. A unit update in the list from sum $a$ by vector $b$ gives $[a+b]=[a]+[b]$ at any target scale above $\norm a/3+\norm b$: route $a/3$ along each of the three edge-disjoint paths to the target and $b$ on a direct edge. Telescoping proves all integer relations among short vectors at $s>r(\sqrt n/2+O(n^{1/3}))$, so $P_r\to P_s$ factors through $D_r$.

For the opposite bound use $L=P\Z^N$, $N=n+1$, with $P$ orthogonal projection off the all-one vector. Its shortest length is $\ell=\sqrt{1-1/N}$ by the squared-differences formula for variance. The class $\xi=\sum_i[Pe_i]$ for $r>\ell/3$ survives to $r_*=\sqrt N/6$. For short $v=Pz$ choose $p(v)\in(-1/2,1/2)$ representing the coordinate mean of $z$ modulo one; it exists because for its fractional part $t$, $\norm v^2/N\ge t(1-t)$ by the integer inequality $j^2\ge j$. Suppose four demands violate preservation of the sum of these means. Scale by $1/\sqrt N$ (flows now have norms $<1/6$). Up to signs and permutation the means $a\ge b\ge c\ge d'$ sum to one. Put $s=c+d'$, $u=1/2-a$, so $0<s\le1/2$ and $0<u\le s/2$. For $s\le1/5$ set $U=(V_1-V_2)/2$, $Z=(V_1+V_2)/2$ for the scaled demands. The two outward flow sums from these two vertices and the parallelogram identity give
\[
1/9>(\norm U-1/6)_+^2+\norm Z^2.
\]
But $\norm Z^2\ge s(1-s)/4$ and $\norm U^2+\norm Z^2\ge1/4-s^2/2$, and the right side is increasing in these two quantities when expressed in them. This gives at least $((\sqrt{1-s-s^2}-1/3)^2+s-s^2)/4\ge1/9$ by $s-5s^2+9s^4\ge0$.

For $1/5\le s\le1/2$, set $A_1=\norm{V_1}^2\ge1/4-u^2$. Split the three incident edges into their common mean and deviations; the opposite triangle's divergence has operator norm $\sqrt3$. Thus
\[
Q<\tfrac43A_1+(1/2+\sqrt{1/12-A_1/3})^2\le7/12+u/\sqrt3-u^2 .
\]
The last expression uses monotonic decrease in $A_1\ge3/16$. The fractional-mean bound gives $Q\ge1-a^2-b^2-s^2$ and $Q\ge1-a^2-(1-a)b$; if $d'<0$, first replace $(c,d')$ by $(s,0)$ in the lower estimate, valid by $s<c\le1/2$. Subtracting the first lower bound on $[1/5,1/3]$ yields $1/12+u^2+(1/\sqrt3-2s)u-s+2s^2<0$, and subtracting the second on $[1/3,1/2]$ yields $1/12+u^2+(1/\sqrt3-s)u-s/2<0$. Both inequalities follow by checking $u=0,s/2$ and then the endpoints in $s$ (convex in the first interval, decreasing in the second). Thus the flow cannot violate preservation. The resulting homomorphism assigns $\xi$ value one. For finite characteristic $p$ use the integral homomorphism $Np(v)$ if $p\nmid N$. One may instead take $N=n$ and pad by a long orthogonal circle: projection and inclusion are nonexpansive. This proves the coefficient $1/2$ as a lower bound in every characteristic and the claimed integer and characteristic-zero asymptotic.

\section{A finite variational formula in positive characteristic}
Fix a prime $p$ and choose residues $0,\ldots,p-1$. Write $J=(j_1,\ldots,j_4)$ with $\sum j_i=pq_J$ and let $D$ be the divergence map on an oriented $K_4$. For $1\le a<p$ let $\nu_a$ range over centred laws on $[-1,1]^6$ with $(Dg)_i\in j_i a/p+\Z$. For a probability vector $\theta$ on the nonzero residues and $\phi:\F_p\to\F_p$ with $\phi(0)=0$ define
\[
\begin{split}
\tau_J(\theta)^2&=\min_{\nu_a}\max_e\sum_a\theta_a\mathbb E_{\nu_a}g_e^2,\\
\mathcal V_\phi&=\{J:\sum_i\phi(j_i)\ne q_J\bmod p\},\\
C_p&=\max\{1/6,\ \max_{\theta,\phi}\min_{J\in\mathcal V_\phi}\tau_J(\theta)\}.
\end{split}
\]
The violation set contains a tuple with a fourth zero: otherwise $j-p\phi(j)$ is additive modulo $p^2$ and reduces to the identity modulo $p$, which is impossible. Centred flow laws exist by using a star and randomly shifting its edges by integers to centre them. Any square-integrable centred law can be restricted to $[-1,1]^6$ without increasing moments: in each edge with fractional part $t$, select $t-1$ on the largest mass $\mathbb Et$ of fractional parts, and $t$ elsewhere (split a threshold atom). If the threshold is $c$, this minimizes $(s-(c-1/2))^2$ within the residue, while keeping mean zero. Integer edge shifts preserve divergence residues. Carath\'eodory on the six means and six second moments gives at most thirteen atoms. Compactness gives minima, and $\tau_J^2$ is 1-Lipschitz in $\theta$ for the $\ell^1$ norm.

\begin{theorem}\label{asymp}
For any field of characteristic $p$,
\[
3C_p\sqrt n-O_p(n^{1/6})\le M_n^k\le3C_p\sqrt n+O(n^{1/3}),
\]
with an absolute constant on the right.
\end{theorem}
\begin{proof}[Lower bound]
The preceding construction gives the term $1/6$. For a maximizing pair $(\theta,\phi)$ choose $a_i$ with frequencies within $O_p(1/n)$ of $\theta$. Write $a=(a_i)$, take $L=\Z^n+\Z a/p$, and give it the Euclidean norm
\[
\norm x^2=(1-\delta)\sum_i x_i^2+
\delta\sum_b\Big(\sum_{i:a_i=b}x_i\Big)^2,\qquad\delta=n^{-1/3}.
\]
Each coordinate vector has norm one. A flow at $s=\rho\sqrt n$ realizing a violating tuple gives empirical laws by taking a uniform row in each residue group. Their weighted second moments are at most $\rho^2/(1-\delta)$. Each coordinate mean times its group weight has absolute value at most $\rho/\sqrt{n\delta}$. Centre it by adding an independent integer supported on the two integers about the negative mean. The added variance is at most the absolute mean, and the cross term only reduces the second moment. Apply the bounded-support reduction to obtain, for $C_p>1/6$,
\[
 C_p^2\le \rho^2/(1-\delta)+(p-1)\rho/\sqrt{n\delta}+O_p(1/n).
\]
Thus no violating flow is possible at $\rho=C_p-K_p n^{-1/3}$ with large $K_p$. Choose $\chi:\Z^n\to\F_p$ with $\chi(a)=1$. The functional $[h+ja/p]\mapsto\chi(h)+\phi(j)$ preserves every relation at $s$, since the integer parts of its four demands sum to $-q_Ja$. It evaluates to one on the kernel class $\sum_i a_i[e_i]$ present for $r>1/3$. Letting $r$ decrease to $1/3$ proves the estimate.
\end{proof}

We need the following rounding extension. If $A$ has at most $n$ unit-ball columns and $Z_i$ are independent uniformly bounded centred rows of fixed width, then outside any fixed positive failure probability one can change $O(n^{5/6})$ rows by integer shifts to a bounded array $U$ with
\[
 \norm{AU^{(e)}}^2\le\sum_i\mathbb E Z_{i,e}^2+O(n^{5/6})
\]
in every column. Indeed set $b=n^{2/3}$ and $S=(AA^t+bI)^{-1}$. The covariance argument of Lemma~\ref{walk} bounds $AZ^{(e)}$ by $O(\sqrt n)$ and the smoothed squared norm $\norm{bSAZ^{(e)}}^2$ by the stated moment sum plus $O(n^{5/6})$. The smoothed covariance has operator norm $O(b)$ and trace at most the sum. For each successful sample $\Delta^{(e)}=A^tSAZ^{(e)}$ is bounded coordinatewise by $Kn^{-1/6}$. Independently retain a row with probability $1-\eta$, $\eta=2Kn^{-1/6}$, and otherwise replace it by a bounded random point of its integer translate with mean $-(1-\eta)\Delta_i/\eta$ (use adjacent integers coordinatewise). The image in column $e$ has mean $m_e=(1-\eta)bSAZ^{(e)}$ and fluctuation $W$ with $\mathbb E\norm W^2=O(n\eta)$, $\operatorname{Var}\langle W,m_e\rangle=O(\eta bn)$ by $\norm{A^tbS}_{\rm op}^2\le b$. Markov and Chebyshev, also for the number of replacements, prove the claim.

In a single column with fixed coordinate residues, centred bounded independent laws of total second moment at most $c^2n$, $c\ge1/2$, admit a common dominant component in the graph with squared norm $\norm{Ax}^2\le c^2n+K n^{5/6}$ and unit coordinate moves. Each law has probability $>.9$ of a sample with a nearby candidate in this component. Use the rounding extension with failure $.01$, then the greedy squared-radius and two-union Hamming variance arguments of Lemma~\ref{walk}. Bounded integer replacements cost only a bounded number of unit moves per row. To see the component is common to all laws with these uniform bounds, interpolate to the independent mean-zero rounding to the two points nearest zero in each residue class; this has second moments at most $1/4$ per coordinate. Every interpolation preserves the moment bound. Local constancy follows from continuity in total variation and shared successful samples as before. Increasing $K$ also connects any other bounded candidate within $O(n^{5/6})$ rows of the same successful sample and with squared norm at most $c^2n+O(n^{5/6})$.

\begin{proof}[Upper bound in Theorem~\ref{asymp}]
Normalize $3r=1$. The integer upper bound reduces to killing the following kernel in $P_s/pP_s$:
\[\ker(D_r/pD_r\to L/pL),\qquad s=C_p\sqrt n+K'n^{1/3}.\] Choose a basis of $D_r/pD_r$ from short vectors, retaining the ones with nonzero coefficients $a_i$ for the element in question. Write $Ae_i$ for these vectors, so $Aa=pv$ with $v\in L$, and $Z_*=\sum_i a_i[Ae_i]$. In each residue $j$ take the common component for $ja_i/p$ with $c=3C_p$. On it the following is constant:
\[
 X_j=[Ax]-\sum_i(x_i-ja_i/p)[Ae_i],\qquad X_0=0.
\]
Indeed $Ax\in L$ and the three-path relation applies to each change, by the bound $3C_p\sqrt n+O(n^{1/3})$. For $J$ with $\tau_J(\theta)\le C_p$ (using the actual coefficient frequencies), independently sample flow rows from the minimizing $\nu_{a_i}$. The four divergence columns are centred, bounded by three and have respective total second moments at most $9C_p^2 n$ by Cauchy--Schwarz. With probability $>.6$ all four have common-component candidates. Require in addition the six-column rounding extension, which produces flows of $A$-image norms $<s$ and divergence columns within $O(n^{5/6})$ rows of the samples. Their divergence $A$-images have radius at most $3C_p\sqrt n+O(n^{1/3})$, and so these are candidates in the same components. The four symbols sum to zero by this flow, giving $\sum_{j\in J}X_j=q_J Z_*$. If $Z_*\ne0$, send it linearly to one. The resulting values of $X_j$ form a $\phi$ with every violating tuple satisfying $\tau_J(\theta)>C_p$, a contradiction. Constants are absolute: the number of columns and row bounds are fixed, $C_p\le1/2$ by the star construction with centred two-point rounding, and the relations are applied one tuple at a time. Fixed small dimensions are accommodated with long orthogonal circle factors and an enlarged constant. Field extensions do not change which maps are nonzero.
\end{proof}

\section{The uniform gap in characteristic three}
When $p=2$ the violating tuples have two ones and two zeros. Choose opposite demands of $\pm1/2$ and route them equally on the three edge-disjoint paths, using both signs. This gives $C_2=1/6$.

For characteristic three take $L=\Z^n+\Z\mathbf1/3$. For $v\in L$ denote its residue by $h(v)\in\{-1,0,1\}$. Set $\rho=\sqrt2/(3(1+\sqrt3))$, $s=\rho\sqrt n$. A relation violating preservation of the sum of $h$ has, up to sign and ordering, residues $(1,1,1,0)$. Set $x=\norm{v_4}^2/n$ and write $W$ for the squared norm of the first three demands after centring by their common mean. At each zero coordinate of $v_4$ their three entries lie in $1/3+\Z$ and sum to zero, with squares summing to at least $2/3$. Hence $W/n\ge(2/3)(1-x)$. Splitting the three edges at vertex four into mean and deviations and applying the opposite triangle divergence bound gives
\[
 \sqrt{W/n}<3\rho+\sqrt{3\rho^2-x/3}\le\sqrt{(2/3)(1-x)}.
\]
The second inequality is equality at zero; the squared derivative magnitudes are $1/(108\rho^2-12x)>1/(6-6x)$ for $0\le x<9\rho^2$. This contradiction proves $[v]\mapsto v_1-h(v)/3$ is an integer homomorphism at $s$, where $v_1$ is the first coordinate. Modulo three it detects $\sum_i[e_i]$, in the kernel for $r>1/3$.

For the upper bound take a violating triple with fourth zero. In each residue group the fractional parts of its three demands have sum zero, one or two. In the zero case use zero demands; in the one case write the parts as $b$ and choose $b-e_i$ with probability $b_i$; in the two case take the complementary vector $b$ and use the negative of that demand law. We show a maximal edge second moment of at most $c_*^2=2/(9(1+\sqrt3)^2)$, with a uniform improvement when $b$ stays away from uniform.

Give the six edges positive resistances of sum one. The energy-minimizing flow is linear in the demands and therefore centred. The minimum maximal edge second moment equals the supremum of expected minimum energies over the resistances: the upward closure of edge moment vectors from centred assignments to the finitely many possible demands is convex and closed, and strict separation gives a nonnegative weight vector, which can be made positive by a slight uniform mixture. The expected minimum energy is $\sum_{i<j} b_i b_j R_{ij}$ by the variance identity for the resistance quadratic form, where $R_{ij}$ is effective resistance between terminals.

Write $x_i$ for resistances opposite terminal $i$ and $y_i$ for the resistances to the fourth vertex. Eliminating the fourth potential by completing the square gives equivalent conductances $c_i=1/x_i+1/z_i$, $z_i=(y_1y_2+y_2y_3+y_3y_1)/y_i$. This preserves energy by the potential variational principle (complete the squares against the flow). Direct and two-edge path routing gives $R_{ij}=u_i+u_j$ with $u_i=c_i/(c_1c_2+c_2c_3+c_3c_1)$. This is the squared distance of $\sqrt{u_i}e_i$ and $\sqrt{u_j}e_j$. Their $b$-variance is at most the circumradius squared, equal to
\[
 \frac{\prod_{i<j}(u_i+u_j)}{4\sum_{i<j}u_i u_j}=\frac{K(R-P)}4,
\quad
 K=\sum_i1/c_i,\quad r_i=\frac1{Kc_i},\quad R=\sum_{i<j}r_i r_j,\quad P=r_1r_2r_3.
\]
The identity follows by $u_i=K r_jr_k$ for complementary indices. Put $t_i=z_i/\sum_jz_j$, $w_i=t_j^2+t_jt_k+t_k^2$. Then $\sum y_i=\sum w_i z_i$. Cauchy--Schwarz gives $1\ge K A_0$, where $A_0=\sum_i r_i(1+\sqrt{w_i})^2$. Put $h=1+\sqrt3$, $v_i=t_i-1/3$, $\beta_i=r_i-1/3$, and define $v^tLv=\sum_i r_i(v_j-v_k)^2$. Rationalizing the difference of square roots gives $2\sqrt{w_i}\ge\sqrt3(t_j+t_k)+(t_j-t_k)^2/4$, whence
\[
 A_0\ge h^2/3-h\beta^t v+\tfrac12v^t(I+L/2)v.
\]
On the zero-sum plane the minimum divided by $h^2$ is
\[
 \frac13-\frac12\beta^t(I+L/2)^{-1}\beta
 =\frac98(R-P)+\frac{R(8-27(R-P))}{32(2+3R/4)} .
\]
Use the two-by-two adjugate with $\operatorname{tr}L=2$, $\det L=3R$, $\norm\beta^2=2/3-2R$, $\beta^tL\beta=R-9P$. Since $R-P=\prod(1-r_i)\le(2/3)^3$, this proves the bound $c_*^2$. In a sequence approaching equality, $K\le1$ and neither $K$ nor $R$ can vanish; the nonnegative remainder then forces $r$ to approach uniform. The triangles thus approach a nondegenerate equilateral triangle along a subsequence. Its variance differs from squared circumradius by the squared distance of its $b$-barycentre from the circumcentre, so $b$ must approach uniform. In particular an absolute gap $\eta>0$ in squared energy applies whenever $\max_i|b_i-1/3|\ge1/60$.

For $p\ne3$ set $g(j)=j-p\phi(j)\pmod{p^2}$. If $g$ is not odd, the violating tuple $(x,-x,0,0)$ gives the improvement in all groups. Otherwise choose $x,y$ violating additivity. For any $z$, one of $(y,z),(x,y+z),(x+y,z)$ violates additivity by cancellation and gives a violating triple by oddness. Let $m(t)$ be the $\theta$-mass of $a$ whose fractional part $at/p$ is within $1/60$ of $1/3$ or $2/3$. Its mean over $t$ is at most $1/6$: if $p<20$ the intervals are missed; otherwise use total length $4/60$ plus $2/p$. Choose $z$ with $m(z)+m(y+z)\le1/3$. The second coordinate of the resulting violating pair forces separation of $b$ from uniform on at least $2/3$ of the mass. Thus this tuple has $\tau_J^2\le c_*^2-2\eta/3$, after mixing the group laws and applying the bounded-support reduction. This gives the uniform gap by Theorem~\ref{asymp}. The lower bound already proved attains $3c_*=\sqrt2/(1+\sqrt3)$ in characteristic three.

\section{All flat two-tori and repeated connectivity drops}
If $v=a+b$ and $\langle a,b\rangle\ge0$, then $[v]=[a]+[b]$ as soon as $v$ is short. Route $(v,-a,-b,0)$ by $f_{0i}=v/3$, $f_{12}=(b-a)/3$, $f_{13}=-a/3$, $f_{23}=-b/3$, each of norm at most $\norm v/3$. Both nonzero summands are strictly shorter. The indecomposable nonzero vectors are precisely those with no equal-or-shorter representative outside $\{v,-v\}$ in their $2L$ class: combine $v$ and the alternative $w$ to obtain $(v+w)/2$ and $(v-w)/2$, or reverse that argument. Thus at most $2^n-1$ unoriented vectors generate across all scales; relations still involve all demands. In an orthogonal lattice the short basis vectors generate by coordinate splitting, so $N_r=0$. The two-type is that of a torus with a circle for each basis length at least $3r$, with natural coordinate projections on homotopy and homology.

For an arbitrary planar lattice take $u$ shortest and $v$ shortest independent, with sign chosen so that $0\le q=-\langle u,v\rangle\le\norm u^2/2$. Put $a=\norm u$, $b=\norm v$, $c=\norm{u+v}$, $t=\norm{v-u}$. Then $a\le b\le c\le t$. The vectors form a lattice basis because a nonzero lattice point in the centred fundamental parallelogram would contradict the minimality of $u$ on its line or $v$ off that line. The three nonzero $2L$ classes have shortest representatives $u,v,w=u+v$: for the third class a coefficient of $v$ of magnitude at least three has normal component of length at least $3\sqrt3 b/2>c$, and with coefficient one the minimum odd coefficient of $u$ gives $w$ (possibly tied with $v-u$). Equal-length ties also allow the preceding decomposition rule. Thus the short members of $\{u,v,w\}$ generate.

Write $\mu$ for the minimum maximal edge norm of a flow with demands $(w,-v,-u,0)$. By divergence and the six-edge routing, $c/3\le\mu\le t/3$. Before $w$ becomes short and after its additive relation appears, the kernel is zero. In the remaining window $c<3r\le t$, the only short vectors are multiples of $u$ and $\pm v,\pm w$: coefficient of $v$ of magnitude at least two gives normal component at least $\sqrt3 b\ge t$, and $\norm{v+2u}^2-t^2=3a^2-6q\ge0$ excludes the additional vectors with coefficient one. Use $[ku]=k[u]$. Four nonzero $v$-coefficients in a relation give exact signed balance of $v$ and $w$, comparing the two coordinates. With two nonzero $v$-coefficients a possibly nontrivial relation, up to signs and permutation, has demands $(w,-v,-ku,-(1-k)u)$ for integer $k$. Swapping its last two demands and averaging in suitable proportions yields $(w,-v,-u,0)$, because zero and one lie between $k$ and $1-k$. Edge lengths are still strictly below $r$. Hence $\pi_2$ is freely generated by $[w]-[u]-[v]$ exactly in $(c/3,\mu]$, with identity maps in that interval; otherwise it is zero. The fundamental group is free abelian on the basis vectors not yet short. Integral $H_2$ adds the small-scale bar $(0,a/3]$ to the positive-birth bar, if nonempty.

Take $a=b=1$ and vary $c$ from one to $4/3$. At the equilateral starting point $\mu=d>1/3$, and at $c=4/3$ one has $\mu=c/3$. For the latter, use $w/3$ from the first vertex to each other vertex and route length $c/3$ parallel to $v-u$ from the terminal with demand $-u$ to that with $-v$. The remaining two lengths are $\sqrt{(3t/2-c)^2+c^2/4}/3\le c/3$. By continuity of the quotient norm, $3\mu/c>1$ can be chosen arbitrarily close to one with $1<c<\sqrt2$. For any $m$, choose $h>3\mu/c$ with $h^m<\min(c,\sqrt2/c)$ and take an orthogonal product of $m$ copies rescaled by $1,h,\ldots,h^{m-1}$. Over the window of their positive-birth bars, $h^{m-1}<3r<\sqrt2$, so the fundamental group is zero and no short vector crosses factors. Multiple-factor relations cancel in opposite pairs and single-factor flow feasibility is unchanged by projection and inclusion. The kernel splits as the direct sum of the individual groups and the bars are disjoint. In particular, the complex drops from 2-connected to 1-connected at each of the $m$ births.

\section*{Scope and related work}
The degree-one formula is a special case of Virk's length-quotient
calculation (\href{https://arxiv.org/abs/1709.05164}{arXiv:1709.05164v4},
Theorem~5.7). In \href{https://arxiv.org/abs/2103.07158}{arXiv:2103.07158v2},
Virk detects particular degree-two footprints. Adams and collaborators
study finite torus grids in the $\ell^1$ metric
(\href{https://arxiv.org/abs/2502.07134}{arXiv:2502.07134v2}).
Our repeated flat examples are not the first counterexamples to connectivity
monotonicity: Virk's earlier example uses a metric on $S^3$
(Found.\ Comput.\ Math.\ 22 (2022), 469--475).
We solve neither the full homotopy-type question for flat tori nor
realization of arbitrary nonsurjective sequences.

We took inspiration from the local rounding lemma in the
\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/PlanarCrossing/ApproximateSpans.lean}{GLn repository}.
No theorem from that repository is used as a mathematical input.
\par\medskip\noindent AI tools used: ChatGPT
\end{document}